\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact invariant-derivative divisibility for formal groups of arbitrary height},pdfauthor={Robert Barritz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Zp}{\mathbb Z_{(p)}}
\newcommand{\vp}{v_p}
\newcommand{\FF}{\mathcal F}
\newcommand{\HH}{\mathcal H}

\newcommand{\EditionEvidenceLink}[1]{\href{https://doi.org/10.5281/zenodo.25604216}{\textit{#1}}}
\PaperTitle{Exact invariant-derivative divisibility for formal groups of arbitrary height}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{23 December 2026}
\begin{document}
\PaperTitleBlock
\begin{abstract}
Let $p$ be prime and $h\ge2$. We determine the largest power of $p$ dividing every coefficient of every $n$th invariant derivative of a one-dimensional commutative formal group law over a $p$-torsion-free $\Zp$-algebra, assuming its $p$-series is divisible by $p$ in degrees below $p^h$. The extremum is attained by a monomial in the integral Honda law. We give a factorial-valuation formula and reduce its minimization to at most $h$ candidate degrees, with this count independent of $n$. We also characterize all attaining Honda degrees and give the least eventual periods and exact starting orders for the exponent, the smallest attaining degree and the entire set of attaining degrees. The argument compares terms in Lagrange inversion with two pure terms of neighboring multiplicities.
\end{abstract}
\PaperFullLeanAssuranceStatus{This refers to the mathematical statements of Theorems 1, 3 and 4 and the conclusion of Lemma 2, under the stated hypotheses. The 158-module source build and kernel replay, supplementary local verification and explicit height-two bridge passed. The written normalization argument has a separate proof. Literature comparisons and the prior-bound arithmetic example have separate evidence. Two fresh-context AI reviews supported the principal results. No human specialist has examined the mathematics.}

\section{Introduction}
Katz's invariant-derivative problem concerns how much $p$-divisibility can be guaranteed after repeated differentiation in the coordinate of a formal group \cite{Katz}. Related Lubin--Tate estimates occur in $p$-adic Fourier theory \cite{BK}. For the height condition used here, Alderliefste \cite[Theorems A--B and Proposition 3.1]{Ald} proves general lower bounds, sharp slopes and sharpness at distinguished orders, leaving the exact minimum at every order open in his version 3, \S1.6 and \S6. Righi \cite{Righi} determines the height-two minimum, identifies the Honda witness, and proves attainment for individual laws whose degree-$p^2$ coefficient is non-nilpotent modulo $p$. We include height two as the endpoint of a uniform arbitrary-height theorem and attribute the overlapping height-two formula and witness to that work. Version 3.5 of Righi also reports exploratory higher-height computations, outside its proved claims. These suggest that the minimum first exceeds both bounds of Alderliefste at order $p(p^h-1)+p^2$, and that it agrees across the exact-height laws tested. For example, at $p=2,h=3,n=18$ the recursion of Alderliefste gives 14 and our minimum is 15. Our emphasis is on the proved higher-height minimum, its short rule and the complete attainment structure.

Fix a prime $p$, $h\ge2$, $q=p^h$ and $Q=q-1$. Let $R$ be a commutative $\Zp$-algebra on which multiplication by $p$ is injective. Write $\FF(X,Y)$ for a one-dimensional commutative formal group law over $R$, and $[p]_{\FF}(t)$ for its $p$-fold sum. We assume
\begin{equation}\label{height}
[p]_{\FF}(t)\in pR[[t]]+t^qR[[t]].
\end{equation}
This allows height greater than $h$ and coefficient rings with zero divisors. Put $D_{\FF}=a_{\FF}(t)\frac{d}{dt}$, where $a_{\FF}(t)=\partial_2\FF(t,0)$. Let $e(n)$ be the greatest nonnegative integer $d$ such that $D_{\FF}^n f\in p^dR[[t]]$ for every such $R,\FF$ and every $f\in R[[t]]$. The universal quantifier over laws is essential to the statement.

The main obstruction to an exact answer is that a general normalized logarithm has many coefficients. In Lagrange inversion, products of these coefficients may in principle have smaller valuation than any term in the Honda logarithm. Products involving a high-index logarithm coefficient have valuation strictly greater than the least-residue Honda term. For the other products, a multinomial identity bounds the valuation below by the lesser valuation of two neighboring pure terms, giving the universal lower bound. In the Honda law, any non-pure term necessarily involves a high-index coefficient. This strict comparison ensures attainment. Section 4 rewrites the minimum by splitting the degree into its quotient and residue modulo $q$, and Section 5 derives the periods using base-$p$ borrows.

\begin{theorem}[Universal extremality]\label{main}
Put $E(0)=0$. For $n>0$ define
\begin{equation}\label{min}
 E(n)=\min_{0\le a\le\lfloor(n-1)/Q\rfloor}
 \left\{\vp(k)+\vp((n+a-1)!)-\vp(a!)-a\right\},\qquad k=n-Qa.
\end{equation}
Then the universal exponent is $e(n)=E(n)$. The law $\HH$ over $\Zp$ with logarithm
\begin{equation}\label{hlog}
 L_H(t)=\sum_{j\ge0}\frac{t^{q^j}}{p^j}
\end{equation}
satisfies \eqref{height}. For every minimizing $a$ in \eqref{min}, $D_H^nt^{n-Qa}(0)$ has valuation exactly $e(n)$. At order zero the constant $1$ attains the bound. For $n>0$ a Honda monomial attains the bound at the origin precisely when its degree is one of the minimizing degrees in \eqref{min}.
\end{theorem}

\section{Integral normalization and coefficient extraction}
Since all positive integers prime to $p$ are units in $R$, the map $R\to A=R[1/p]$ is injective and $A$ is a rational algebra. The normalized logarithm $L$ over $A$ has linear term $t$ and satisfies $L(\FF(X,Y))=L(X)+L(Y)$. Integral strict changes of coordinate preserve \eqref{height} and conjugate $D_{\FF}$ by substitution. Indeed, a strict integral series and its compositional inverse preserve $p^dR[[t]]$ for each $d$, and modulo $p$ conjugation by them preserves order of the $p$-series. By integral $p$-typicalization \cite[Corollary 2.11]{Haz} we may choose a strict coordinate for a $p$-typical law. Its logarithm is $L(t)=\sum_{j\ge0}\ell_j t^{p^j}$, with $\ell_0=1$, by \cite[Theorem 2.8 and (4.1.1)]{Haz}.

\begin{lemma}[Normalized coefficients]\label{normalize}
After a strict integral change of coordinate the logarithm is
\begin{equation}\label{norm}
L(t)=t+\sum_{j\ge h}\frac{B_j}{p^{\lfloor j/h\rfloor}}t^{p^j},\qquad B_j\in R.
\end{equation}
\end{lemma}
\begin{proof}
Write $g=[p]_{\FF}$, $d=p^j$ and $r_j=\lfloor j/h\rfloor$. Comparing the coefficient of $t^d$ in $L(g)=pL$ gives, for $j>0$ (the basic recursion also appears in \cite[Lemma 2.4]{Ald}),
\[
 p(1-p^{d-1})\ell_j=\sum_{i<j}\ell_i[t^d]g^{p^i}.
\]
If $j-i<h$, the coefficient on the right is in $pR$, because $g^{p^i}$ modulo $p$ has order at least $qp^i>d$. If $j-i\ge h$, then $r_i\le r_j-1$. Induction on $j$ places every summand in $p^{1-r_j}R\subset A$. Since $1-p^{d-1}$ is a unit, $p^{r_j}\ell_j\in R$. In particular $\ell_i\in R$ for $i<h$. Successively for $1\le i<h$ use the coordinate $u_i(t)=\FF(t,-\ell_i t^{p^i})$, where the logarithm coefficient and the law are those at the current stage. Here the old coordinate is $u_i(t)$ in the new variable $t$, so the new logarithm is $L(t)+L(-\ell_i t^{p^i})$. Thus the coefficient at $p^i$ vanishes, earlier coefficients are unchanged and the logarithm stays $p$-typical. Applying the same denominator estimate to the resulting law gives \eqref{norm}.
\end{proof}

The logarithmic coordinate converts $D_{\FF}$ to ordinary differentiation in $z=L(t)$, by differentiation of the logarithm identity in the second variable; see also \cite[Lemma 2.1]{Ald}. For $k,n>0$ we obtain
\[
 D_{\FF}^nt^k(0)=n![z^n]\bigl(L^{-1}(z)\bigr)^k.
\]
Lagrange inversion gives $\frac{k}{n}[t^{n-k}](t/L(t))^n$ for the coefficient on the right. Expand the negative power by the binomial and multinomial formulas. Each term is indexed by nonnegative integers $b_j$ of finite support ($j\ge h$), with
\begin{equation}\label{counts}
 M=\sum_{j\ge h}b_j,\qquad n=k+\sum_{j\ge h}(p^j-1)b_j.
\end{equation}
It equals $(-1)^M\prod B_j^{b_j}$ times the rational scalar
\begin{equation}\label{scalar}
 S=\frac{k(n+M-1)!}{\prod_j b_j!\;p^{\sum_j\lfloor j/h\rfloor b_j}}.
\end{equation}
The expansion is finite at a fixed order. Constant monomials have zero derivative at positive orders, and degrees $k>n$ give zero at the origin. All ring-valued factors are integral in \eqref{scalar}. For the single slot $j=h$ with multiplicity $a$ its scalar has exactly the valuation in \eqref{min}. Denote the arithmetic minimum in \eqref{min} by $E$ for the rest of the proof.

\section{Comparison of the scalars}
Write $s_p(k)$ for the sum of the base-$p$ digits of $k$, and put
\[
 c=\frac1{p-1}-\frac1Q,\qquad B=\frac{Q}{p-1}-1=Qc=p+p^2+\cdots+p^{h-1}.
\]
Legendre's identity is $\vp(m!)=(m-s_p(m))/(p-1)$. For a pure term with $n=k+Qa$, factorial divisibility applied to $(k-1)+qa$, together with $\vp((qa)!)-\vp(a!)=aQ/(p-1)$, gives $\vp(S)\ge\vp(k!)+Ba\ge0$. This is the pure-term analogue of the actual exponential-coefficient estimate of \cite[Proposition 3.5]{BK}. In particular $E\ge0$.

\subsection{High logarithm indices are strictly more expensive}
Using $n+M-1=(k-1)+\sum_j p^j b_j$, the multinomial coefficient for the blocks of this sum is an integer. Hence
\[
\begin{split}
\vp(S)&\ge \vp(k!)+\sum_j b_j\left(\frac{p^j-1}{p-1}-\left\lfloor\frac{j}{h}\right\rfloor\right),\\
\vp(S)-cn&\ge \frac{k}{Q}-\frac{s_p(k)}{p-1}
 +\sum_j b_j\left(\frac{p^j-1}{Q}-\left\lfloor\frac{j}{h}\right\rfloor\right).
\end{split}
\]
If $d_j=\lfloor j/h\rfloor\ge1$, the summand in parentheses is at least $1+q+\cdots+q^{d_j-1}-d_j\ge0$, and for $j\ge2h$ it is at least $q-1$. Write $k=qv+w$ with $0\le w<q$. Since $s_p(v)\le v$, $s_p(w)\le h(p-1)$ and $k/Q\ge v$, the first two terms are bounded below by $-h$. As $Q>h$, any use of a slot with $j\ge2h$ therefore gives $\vp(S)>cn$.

To compare with $E$, take the least positive residue $1\le r\le Q$ of $n$ modulo $Q$, and write $n=r+QT$. The single-slot price is then
\begin{equation}\label{baseline}
 V(r,T)=BT+\vp(r!),
\end{equation}
because the base-$p$ expansions of $qT$ and $r-1$ occupy disjoint positions. The difference $V(r,T)-cn=r/Q-s_p(r)/(p-1)$ is nonpositive: each digit of $r$ has weight at most $p^{h-1}\le Q/(p-1)$. Thus $E\le cn$ and all high-index terms have valuation strictly above $E$.

\subsection{The neighboring pure-term comparison}
Suppose all nonzero $b_j$ have $h\le j<2h$ and $M>0$. Each denominator exponent is now one. Define
\[
 u=n-QM=k+\sum_j(p^j-q)b_j,\quad C=\frac{M!}{\prod_j b_j!},\quad X=\frac{(n+M-1)!}{M!p^M}.
\]
Here $u\ge k>0$, $C$ is integral, and the mixed scalar is $kCX$. The two pure terms of multiplicities $M,M-1$ are both valid at order $n$ and have scalars
\begin{equation}\label{neighbors}
 S_0=uX,\qquad S_1=\frac{(u+Q)pMX}{n+M-1}.
\end{equation}
Both belong to $p^E\Zp$ by definition of $E$. If $p\nmid u$, then $kCX=(kC/u)S_0\in p^E\Zp$.

The main integral comparison is needed when $p\mid u$; a unit multiple of just the first pure scalar is then unavailable. The other degree $u+Q$ is a unit in $\Zp$. The second equality in \eqref{neighbors} shows $pMX\in p^E\Zp$, simply by multiplication by $(n+M-1)/(u+Q)$. For every $j$ with $b_j>0$, $C_j=Cb_j/M$ is the integer multinomial coefficient obtained by deleting one occurrence of type $j$. This provides the integral identity
\[
 C(u-k)=pM\,d,\qquad d=\sum_{b_j>0}\frac{p^j-q}{p}C_j\in\mathbb Z.
\]
Therefore $kCX=CS_0-d(pMX)\in p^E\Zp$. When $M=0$ the term is already pure. This completes the comparison of every scalar in \eqref{scalar}. The proof uses only integer divisibility and multiplication by units in $\Zp$, so its consequences remain valid in $R$ even when $R$ has zero divisors.

\subsection{From the origin to the whole series}
All monomials and hence all series have $D_{\FF}^nf(0)\in p^ER$ in normalized coordinates. A strict integral change of variable transports this assertion back to the original law. To transport the bound from the origin to all coefficients (cf. \cite[Lemma 2.3]{Ald}), view $R[[X]]$ as coefficient ring, which preserves the hypotheses, and apply the origin bound in the variable $Y$ to $f(\FF(X,Y))$. Associativity implies
\[
 a_{\FF}(Y)\partial_Y\FF(X,Y)=a_{\FF}(\FF(X,Y)).
\]
Consequently $D_Y(f(\FF(X,Y)))=(D_{\FF}f)(\FF(X,Y))$, and induction gives the iterated identity. Evaluation at $Y=0$ yields $D_{\FF}^nf(X)\in p^ER[[X]]$.

\subsection{Sharpness and uniqueness of the lowest term}
The law with logarithm \eqref{hlog} is the integral specialization of Hazewinkel's universal $p$-typical law \cite[Theorem 2.3]{Haz} at $V_h=1$, $V_i=0$ for $i\ne h$. Its functional equation specializes to $L_H(t)-p^{-1}L_H(t^q)=t$. Its $p$-series has the required initial coefficients, since $L_H$ and its inverse agree with $t$ in degrees below $q$. In \eqref{scalar}, only indices $h,2h,3h,\ldots$ can contribute, and the factors $B_j$ at those indices are all one. At any degree $k$ that minimizes \eqref{min}, the one-slot term is unique for that degree and has valuation $E$. Each other term has valuation strictly above $E$, so their sum cannot cancel the first term modulo $p^{E+1}$. Conversely, if no minimizing one-slot term occurs at degree $k$, then every term has valuation at least $E+1$. In order zero only degree zero attains at the origin. This proves Theorem~\ref{main}.

\section{A short rule and all attaining degrees}
For the arithmetic analysis write $F_p(x)=\vp(x!)$ and $b_p(x,u)=\vp\binom{x}{u}$ when $0\le u\le x$. For $n>0$ write $n=r+QT$, $1\le r\le Q$. Define the following signed gains for $1\le u\le h-2$, with a test performed only when its condition holds.
\begin{equation}\label{gains}
\begin{array}{lll}
\text{condition}&\text{gain}&\text{degree}\\[2pt]
 u<r,\ u\le T&b_p(r,u)-u-b_p(T,u)&r+Qu\\
 r\le u<T&h-1-u-b_p(u,r)-b_p(T-1,u)&r+Q(u+1).
\end{array}
\end{equation}
Let $\varepsilon$ be the maximum of zero and the available gains.
\begin{theorem}[Short rule and complete attainment]\label{short}
For every positive order,
\begin{equation}\label{shortform}
 e(n)=BT+F_p(r)-\varepsilon,\qquad 0\le\varepsilon\le h-2.
\end{equation}
The smallest attaining degree $k_*(n)$ is $r$ when $\varepsilon=0$, and otherwise the smallest degree from \eqref{gains} with gain $\varepsilon$. Thus $k_*(n)=r+Qb$ for some $0\le b<h$. At zero put $k_*(0)=0$.

The full set $\mathcal A(n)$ of attaining Honda degrees at the origin consists of $r$ if $\varepsilon=0$ and, for each $1\le u\le h-1$, exactly the following additional degrees, subject to the indicated conditions:
\begin{align*}
 r+Qu\quad &\text{if }u<r,\ u\le T,\quad b_p(r,u)=\varepsilon+u+b_p(T,u);\\
 r+Q(u+1)\quad &\text{if }r\le u<T,\quad h-1=\varepsilon+u+b_p(u,r)+b_p(T-1,u).
\end{align*}
At zero $\mathcal A(0)=\{0\}$.
\end{theorem}
\begin{proof}
For $k+Qa=n$ define $C_p(a,v)=F_p(a+v)-F_p(a)-F_p(v)\ge0$. Splitting off the lowest $h$ base-$p$ digits of $k-1$ gives the exact pure price
\begin{equation}\label{price}
 V(k,a)=Ba+F_p(k)+C_p(a,\lfloor(k-1)/q\rfloor).
\end{equation}
Indeed, $n+a-1=qa+k-1$ and $F_p(qx+y)=\frac{Q}{p-1}x+F_p(x)+F_p(y)$ for $0\le y<q$, by Legendre's formula. The same identity and $F_p(k)=F_p(k-1)+\vp(k)$ give \eqref{price}.

Set $G(x)=Bx-QF_p(x)$. For $0<x<q$, $G(x)>0$. To see this, $F_p(x)=(x-s_p(x))/(p-1)$, so $G(x)=\frac{Q}{p-1}s_p(x)-x$, positive because each nonzero digit contributes weight at most $p^{h-1}<Q/(p-1)$. For $0\le x<q$, digit complementation gives $G(x)+G(Q-x)=G(Q)=Q(h-1)$. Finally
\[
 G(qu+s)=G(s)-\bigl(q-Q/(p-1)\bigr)u-QF_p(u),\qquad 0\le s<q.
\]
Equation \eqref{price} also gives the discrepancy identity
\[ Bn-QV(k,a)=G(k)-Q C_p(a,\lfloor(k-1)/q\rfloor). \]
If a pure term competes with the baseline \eqref{baseline}, this gives $G(k)\ge G(r)>0$. The last identity forces $s>0$ and $u<q$: for $u\ge q$, $F_p(u)\ge F_p(q)\ge h$, which would make $G(k)<0$. Thus $k=qu+s$ with $1\le s\le Q$ and $0\le u<q$.

For $u=0$ the degree is $r$. For $u>0$, we have $2\le s+u\le2Q$ and $1\le r\le Q$, so the congruence $s+u\equiv r\pmod Q$ gives two possibilities. If $s+u=r$, then $a=T-u$, $s=r-u$, and \eqref{price} yields the first gain in \eqref{gains}. If $s+u=r+Q$, then $a=T-u-1$, $s=Q-(u-r)$, and the second gain follows from $F_p(s)+F_p(u-r)=F_p(Q)=B-(h-1)$. Both identities are exact. When $0<r<q$ and $u<r$, the valuation $b_p(r,u)$ is at most $h-1$, since it counts the borrows in subtracting $u$ from $r$ in base $p$. Thus a nonnegative first gain needs $u\le h-1$ and a positive one $u\le h-2$. The second gain has the same restrictions directly. Comparing each with the maximum proves both formulas and exhausts the minimizing degrees. The bound on $\varepsilon$ follows since $u\ge1$ for every nonbaseline test.
\end{proof}

For example, when $p=2,h=3$, $Q=7$, $B=6$. For $n=11$, $r=4,T=1$, the first test gives $b_2(4,1)-1-b_2(1,1)=1$. Hence $e(11)=6+3-1=8$ and $k_*(11)=11$, whereas the least residue $4$ costs nine. For $n=15$, $r=1,T=2$, the second test gives gain one, $e(15)=11$ and $k_*(15)=15$. At height two the test range is empty and $e(n)=pT+F_p(r)$, equivalently $\lceil pn/(p^2-1)\rceil-1$ for $n>0$, with least attaining degree $r$ as in \cite{Righi}.

\section{Periods and their exact onsets}
An eventual affine period of $e$ is a positive integer $d$ for which $e(n+d)=e(n)+c_d$ for some constant integer $c_d$ and all sufficiently large $n$. An eventual period of a degree or set requires equality without an additive shift.
\begin{theorem}\label{period}
Set $P=p^{h-2}$, $L=QP$ and $L'=pL$. For every $n\ge h-1$,
\[
 e(n+L)=e(n)+BP,\qquad k_*(n+L)=k_*(n).
\]
Both equalities fail at every $0\le n<h-1$. Every eventual affine period of $e$ and every eventual period of $k_*$ is divisible by $L$. For the entire attaining set, $\mathcal A(n+L')=\mathcal A(n)$ for all $n\ge h$, and it fails at every $0\le n<h$. Every eventual period of the set is divisible by $L'$.
\end{theorem}
\begin{proof}
For an integer $l\ge1$ and $1\le u\le l$, consider $b_p(x,u)$ with unavailable tests $x<u$ assigned the clipped value $l+1-u$. The minimum of the valuation and $l+1-u$ is unchanged by replacing $x$ by $x+p^l$. In fact $u<p^u$; in base $p$, any borrow chain reaching beyond position $l-1$ must start at a position at most $u-1$, because $u<p^u$. It therefore crosses at least $l+1-u$ positions. If no such borrow occurs, all borrows lie within the first $l$ digits and are determined by $x\bmod p^l$. If $x<u$, the low digits of $x+p^l$ also require a borrow from that high position, giving the same clipped value. This proves the assertion including the unavailable case.

Apply the assertion with $l=h-2$ to the top arguments $T$ or $T-1$ of the binomial valuations in \eqref{gains}. Any positive gain requires a valuation strictly below the clipping threshold $h-1-u$. Thus all positive gains, and hence the smallest maximizing degree, are preserved by $T\mapsto T+P$, provided $T>0$ or $r\ge h-1$. In the latter case the second family cannot occur and the first is covered even at $T=0$. When $h=2$ there are no positive tests. This proves the first two equalities from order $h-1$. For $1\le r=n\le h-2$ the test $u=r$ in the second family after the shift has gain $h-1-r>0$, since $\binom{P-1}{r}$ is prime to $p$ (all low digits of $P-1$ are $p-1$). At $n=0$, the shifted residue is $Q$ and its price is $BP-(h-1)$, with degree $Q$. Both shifts therefore fail at precisely the earlier indices asserted.

For minimality, $e(n)/n\to B/Q$ by \eqref{shortform}. If $d>0$ is an eventual affine period, with constant shift $c_d$, iteration gives $c_d/d=B/Q$. The discrepancy $Bn-Qe(n)$ is periodic with period $d$ in the eventual range. By \eqref{price} and the properties of $G$, its maximum is $G(Q)$ and occurs exactly when $Q\mid n$. Indeed $G(k)\le G(Q)$ with equality only at $k=Q$, while at residue $Q$ the baseline price has zero carry. Hence $Q\mid d$. For $k_*$ the congruence of the degree with $n$ gives the same divisibility. Write $d=Qx$ and take residue $r=1$ with arbitrarily large $T=1+Pj$. At these indices no gain is positive: at $T=1,r=1$ no test is available, and positive gains are preserved by the shift $T\mapsto T+P$. Hence $\varepsilon=0$ and $k_*=1$. If $P\nmid x$, then $\vp(Pj+x)<h-2$, so the second-family test $u=1$ gives positive gain $h-2-\vp(Pj+x)$ after the shift. Both the discrepancy and smallest degree change. Therefore $P\mid x$.

For the full set apply the clipping assertion with $l=h-1$. Every tie in Theorem~\ref{short} compares a binomial valuation with a value below $h-u$. The correction $\varepsilon$ is already periodic with period $P$ in $T$. Thus all ties are invariant under the block shift $p^{h-1}$ once $T>0$ or $r\ge h$, which covers $n\ge h$. For $n<h-1$, the smallest degree changes after one $L$ shift and remains at its new value after the remaining $p-1$ shifts. Initially there is only the degree $n$. At $n=h-1$, the shift by $L'$ adds the degree $h-1+Qh$ because the test $u=h-1$ in the second family has gain zero at $T=p^{h-1}$ and the correction is zero. This degree was initially unavailable.

An eventual set period preserves the smallest member, and is therefore divisible by $L$. Suppose it is $Qx$ with $P\mid x$ and $pP\nmid x$. At residue $r=1$, take arbitrarily large $T=1+pPj$. The correction is zero before and after the shift. The degree $1+2Q$ is an attaining degree exactly if $\vp(T-1)=h-2$, by the second-family equality with $u=1$. It is absent before the shift and present afterwards. This forces the additional factor $p$, proving minimality.
\end{proof}

For $p=2,h=3$ these formulas give the least affine period 14 with drift 12 and the least smallest-degree period 14, both starting at order 2. The entire set has least period 28, starting at order 3.
\section{Scope, further extensions, and assurance}
\subsection{Scope and further directions}
Theorem~\ref{main} concerns the universal exponent on the stated class of laws. Its witness is in the particular Honda coordinate \eqref{hlog}; it does not assert an equal exponent for each law individually. For a fixed prime and height, Theorem~\ref{short} lets a researcher obtain sharp coefficientwise divisibility without constructing the law or iterating the differential operator. The complete tie set and its period can also serve as input for enumeration of periodic attaining-degree choices. Such enumeration and analytic distribution questions are beyond this paper. Another question suggested by Righi’s experiments is whether the individual exponent agrees for all exact-height laws under an appropriate non-nilpotence hypothesis.

\subsection{Research standard, status and verification}
The author's published AI Assisted Mathematical Research Public Release Standard (AIM-R), version 2.6, editorial edition 2 \cite{AIMR}, governs the preparation and verification of this manuscript. The presentation follows the accompanying organization and readability guide \cite{Guide}. The formalization works directly with a commutative formal group law, explicit $p$-series coefficient divisibility, and injectivity of multiplication by $p$. The lower bound is a divisibility equality in the original power-series ring. The upper bound is witnessed by the constant coefficient of the actual integral Honda derivative over $\Zp$. In the namespace \texttt{Honda.AnyHeight}, the formal statement of the numerical minimum is \texttt{exactExponentHonda}. In its subnamespace \texttt{Short}, the short rule is \texttt{sharpHonda}. The origin attainment and period results correspond to \texttt{allDegreesAtPrime}, \texttt{sharpClassification}, and \texttt{fullClassification} in that subnamespace. The formal coefficient-ring quantifiers are at Lean universe level zero. The \EditionEvidenceLink{Theorem and hypothesis map} (\texttt{THEOREM\_MAP.md}) and \EditionEvidenceLink{Lean rebuild instructions} (\texttt{README.md}) are in the exact-edition support archive. The formal coverage concerns the mathematical statements. The comparison with the prior recurrence at order 18 has an independent exact arithmetic check, while the new Honda exponent has a Lean proof. The formalization has no external mathematical library dependency beyond the pinned Lean distribution. The written proof in Section 2 uses customary formal-group terminology and a published typicalization theorem; the Lean proof obtains integral normalization directly by a coefficient recursion. These are two routes to the same normal-form conclusion.

\subsection{AI assistance and actual human assessment}
Claude contributed the arbitrary-height extremality investigation, short formula and selector. Codex developed and formalized the original-ring proof, the full degree characterization and least-period results, and prepared this manuscript and the verification material. The author directed the research and takes responsibility for its release. No human specialist mathematical review has taken place. A fresh-context review of Revision 1 by Claude Opus 5.6 reported no mathematical error, reconstructed the principal arguments, checked the theorem correspondence, and reported a separate 158-module build and replay and a second kernel check of the closure of seven theorem endpoints. Claude also contributed earlier research, so this review has limited independence. A fresh temporary-chat assessment by ChatGPT GPT-6.2 supported the principal theorems, independently checked the written arguments and reported exact numerical tests and a two-pass LaTeX build. It could not run Lean. The documented findings and the actual evidentiary limits inform the corrected support materials. The support material distinguishes the source replay, correspondence and manuscript review from human mathematical examination.

\subsection{Tools and computational resources}
The formal source uses Lean 4.35.0, commit \texttt{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}. Supplementary Python exact-integer comparisons check the arithmetic formulas for finitely many degree sets and period shifts against direct factorial valuations. Claude’s review additionally reports separate finite calculations using direct operator iteration, including laws in scrambled coordinates over a ring with zero divisors. They help detect implementation errors; the theorem endpoints cover arbitrary prime, height and order in Lean. Verification logs, dependency identity and limits belong to the support record.

\subsection{Reproducibility and supporting material}
The archive \emph{Exact invariant-derivative divisibility for formal groups of arbitrary height Support.zip} contains the LaTeX source, pinned Lean sources, theorem and hypothesis map, verification and reproducibility report, exact controls and build instructions. The reader can rebuild the paper with pdfLaTeX and replay each Lean module using the pinned compiler and \texttt{leanchecker}. See \texttt{README.md} for the precise commands and \texttt{Verification\_and\_Reproducibility\_Report.md} for the evidence and trust boundaries.

\subsection{Reuse and declarations}
Original mathematical text and supporting code are prepared under CC0 1.0 Universal. Third-party cited works retain their own terms. No data from private human research projects are used in the proof.

\subsection{Comments and Corrections}
Comments and questions about this paper are welcome, as are suggestions for corrections. Please use the research feedback form at \mbox{\url{https://tally.so/r/XxVr7O}}. If your message concerns a particular result, please include the paper version and the relevant statement or page. Released editions are preserved, and substantive corrections are linked to the versions they affect.

\end{document}